\documentclass[11pt,a4paper,twoside]{article}
\usepackage[hmargin=24mm,top=23mm,bottom=20.5mm,headheight=15pt,headsep=15pt,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage{microtype,fancyhdr,titlesec}
\usepackage[font=small,labelfont=sc,skip=6pt,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Xiaoyu Li},pdftitle={Arithmetic Tensor Costs of Ordered Binary Trees},
 pdfsubject={Entropy, gradient schedules, search trees and wavelet trees},bookmarksnumbered=true}
\titleformat{\section}[block]{\centering\normalfont\large\bfseries}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 3pt}{9pt plus 1pt minus 2pt}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{.62em}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{8pt plus 2pt minus 4pt}%
 \setlength{\belowdisplayskip}{8pt plus 2pt minus 4pt}%
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathcal E}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathsf D}
\newcommand{\C}{\mathsf C}
\newcommand{\lp}{\log_2}
\newcommand{\F}{\mathcal F}
\newcommand{\Dkl}{D_{\mathrm{KL}}}
\newcommand{\crit}{\ell_{\mathrm c}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{17.5}{22}\selectfont\mdseries Arithmetic Tensor Costs of Ordered Binary Trees\par}
\vspace{8pt}
{\large Xiaoyu Li\par}
\vspace{2pt}
{\small University of New South Wales\par}
{\small\href{mailto:xiaoyu.li2@unsw.edu.au}{\texttt{xiaoyu.li2@unsw.edu.au}}\par}
\endgroup
\smallskip
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.8em\rightmargin=1.8em}\item\relax
\small\noindent\textsc{Abstract.}\enspace}{\end{list}}
\begin{abstract}
Merging two ordered lists and breaking ties erases information.
For a tree of such merges we determine the least arithmetic tensor
cost of sharing the output and enough information to recover all ties.
Numbering the records with a given output is optimal among all lossless
side indices, both exactly and with arithmetic and Euclidean errors.
At unit price the growth rate of the number of records determines the
sharp error of a gradient descent schedule. Recursive bisection
maximizes exact cost at every price. For robust cost there is a critical
price $\ell_{\rm c}\simeq0.276702$. Above it, bounded loss from the
optimum is equivalent to the Silver rate. At the threshold the gradient
error can be larger by a factor $2^{\Theta(\sqrt{\log_2 N})}$ on $N$
leaves. Below it the preferred split is biased. We determine the
logarithmic correction to the optimum and give sharp counting bounds
for alternations in search trees and runs in wavelet trees.
\end{abstract}
\section{Introduction}
Two strictly ordered streams of events are merged into a log.
The log records only the source of each event. In a tie it lists
the left event first. A left event followed by a right event can
therefore mean either strict precedence or simultaneity. How much
information must accompany the log to recover every tie? We study
this question on a tree, charging separately for sharing the log and
for sharing the missing information.

\subsection{The recovery problem}\label{intro:arithmetic}
Let $\mathfrak T_N$ consist of the finite rooted trees with $N\ge2$
leaves in which every internal vertex has two children, one left and
one right. Number the leaves from left to right by $[N]=\{1,\ldots,N\}$.
Distribute $m$ visits among the leaves. Each internal vertex merges
its two input lists in rounds. A round takes the next item from the
left, the right, or both, listing the left item first in the last case.
Only the resulting list passes to the parent. The vertices have
separate clocks.

A record $r\in\mathcal A_m$ specifies the leaf counts and all rounds.
Write $\pi(r)=x\in[N]^m$ for the root output, or \emph{history}.
Without ties, $x$ determines $r$ on every tree. When ties are allowed,
we seek a \emph{lossless} side index $g$ making
$r\mapsto(\pi(r),g(r))$ injective. Its alphabet is arbitrary.
In the geometry of~\cite[Section~5]{L2}, place $o,a,c,b$ at
$-1,0,\ell/2,\ell$ with $\ell>0$. Site $a$ holds the record, $o$ the
history, and $c,b$ the side index. In coordinate bases the target is
\begin{equation}\label{target}
 A_m(g)=\sum_{r\in\mathcal A_m}e_{\pi(r)}^{(o)}\otimes e_r^{(a)}
        \otimes e_{g(r)}^{(c)}\otimes e_{g(r)}^{(b)} .
\end{equation}

In arithmetic tensor geometry~\cite{ATG} a wire between sites at
distance $u$ shares a $D$-valued index at cost $u\lp D$. Costs add
in products. Form $U_m$ by summing $2^{o(m)}$ wire products, each of
cost at most $C_m$ and each followed by a real linear map at each site.
Exact comparison requires $A_m(g)=U_m$. Robust comparison allows
\begin{equation}\label{arithmetic}
 A_m(g)=U_m+2^{z_m}B_m+E_m,\qquad
 2^{b_m}U_m,B_m\ \text{integral},\quad
 b_m/z_m\to0,\quad \|E_m\|_F=o(\|A_m(g)\|_F),
\end{equation}
where $b_m\ge0,z_m\ge1$ are integers and $\|\cdot\|_F$ is the
Euclidean norm of the entries. Write $\C_{\T,\rm ex}(\ell)$ and
$\C_\T(\ell)$ for the respective infima of $\limsup_m C_m/m$ over
all lossless $g=g_m$ and all such representations, for fixed $\T$.

\medskip\noindent\textbf{Extremal problem.}
Determine the largest costs per visit
\begin{equation}\label{problem}
 M_N^{\rm ex}(\ell)=\max_{\T\in\mathfrak T_N}\C_{\T,\rm ex}(\ell),
 \qquad M_N(\ell)=\max_{\T\in\mathfrak T_N}\C_\T(\ell).
\end{equation}
Find the exact optimum and all maximizers for each $N,\ell$.
Determine the robust optimum up to $O_\ell(1)$ as $N\to\infty$
and describe trees within a bounded additive gap of it.

\subsection{The information lost in a merge}\label{intro:count}
Fix a history $x$. At every internal vertex, restrict $x$ to its
descendants and write $0$ for a visit to the left child and $1$ for a
visit to the right. This recovers every local interleaving.
A tied round must occupy an adjacent $01$. Conversely, any subset of
these pairs can be tied, since two occurrences of $01$ never overlap.
These local objects are the mixable shuffles of Guo and
Keigher~\cite[Section~3.1]{GK}.

Choices at distinct vertices are independent since resolving a tie
leaves the list sent to the parent unchanged. If $k(x)$ counts all
local occurrences of $01$, the fibre over $x$ thus has size
\[
 |\pi^{-1}(x)|=2^{k(x)} .
\]
For instance $0101$ can mean $0|1|0|1$, $01|0|1$, $0|1|01$ or
$01|01$, with bars separating rounds. On the balanced four-leaf tree,
$x=(1,3,2,4)$ gives $0101,01,01$ and hence $4\cdot2\cdot2=16$ records.

Given $x$, a shortest fixed-length code therefore needs $k(x)$ bits.
Number each fibre and use $g_*(r)=(k(x),j)$ for its $j$th record. With $\D_I(d)=\sum_{i=1}^d\bigotimes_{v\in I}e_i^{(v)}$,
grouping \eqref{target} by fibre size gives, up to coordinate permutations,
\begin{equation}\label{routing}
 T_m=A_m(g_*)=\bigoplus_{k:N_k>0}\D_{oa}(N_k)\otimes\D_{abc}(2^k),
 \qquad N_k=\#\{x\in[N]^m:k(x)=k\}.
\end{equation}
A different numbering only permutes coordinates at $a$.
Other lossless indices may reuse symbols across fibre sizes or reveal
part of the history. Theorem~\ref{price} shows that none costs less.

\subsection{Growth of the number of records}
At label distance $s>0$, three wires realize block $T_{m,k}$ in
\eqref{routing} at cost $L_{m,k}(s)=(\lp N_k+sk)/m$ per visit. There are
at most $1+m(N-1)$ blocks. Their largest cost has the same limit as
the normalized logarithm of the sum
\begin{equation}\label{ft}
 Z_\T(m,s)=\sum_{x\in[N]^m}|\pi^{-1}(x)|^s=\sum_k N_k2^{sk},
 \qquad \F_\T(s)=\lim_{m\to\infty}\frac1m\lp Z_\T(m,s).
\end{equation}

At $s=1$, $Z_\T(m,1)=|\mathcal A_m|$. Suppose the two child counts
grow by factors $X,Y$ per visit. At the root a single round contributes
$X$, $Y$ or $XY$, consuming one, one or two visits respectively.
Thus the growth factor $W$ satisfies $W^2=(X+Y)W+XY$.
For general $s$, give a tie weight $2^s-1$. Summing over the two
resolutions of an adjacent $01$ then gives $1+(2^s-1)=2^s$.
The same argument gives the positive root of
$W^2=(X+Y)W+(2^s-1)XY$, namely
\begin{equation}\label{join}
 J_s(X,Y)=\frac{X+Y+\sqrt{(X+Y)^2+4(2^s-1)XY}}2 .
\end{equation}
Let $W_s(\T;w)$ be the result of iterating $J_s$ from positive
leaf weights $w_i$. A leaf has one record of each length. Hence
$\F_\T(s)=\lp W_s(\T;\mathbf1)$, as proved in Section~\ref{sec:cost}.

\subsection{The role of unit price}
Every record contributes a unit entry regardless of the price, so
\begin{equation}\label{mass}
 \frac1m\lp\|T_{m,k}\|_F^2=\frac1m\lp(N_k2^k)=L_{m,k}(1),
 \qquad L_{m,k}(\ell)=L_{m,k}(1)+(\ell-1)\frac{k}{m}.
\end{equation}
Exact comparison must cover all blocks. Robust comparison can discard
those more than $m^{-1/2}$ below the maximum at $1$, since their
total relative squared norm vanishes. Every limiting line of the
remaining blocks lies below $\F_\T$ and touches it at $1$. The
recursion makes $\F_\T$ analytic, so this line must be its tangent.

\begin{theorem}[Optimal side information]\label{price}
For every fixed tree, the index $g_*$ attains both infima at all
prices $\ell>0$. The costs are
\begin{equation}\label{tang}
 \C_{\T,\rm ex}(\ell)=\F_\T(\ell),\qquad
 \C_\T(\ell)=\F_\T(1)+(\ell-1)\F_\T'(1).
\end{equation}
\end{theorem}
For a uniformly chosen record, $k(\pi(r))/m$ converges in probability
to $\F_\T'(1)$ (Section~\ref{sec:cost}). Already on four leaves the
two costs can favor different trees.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Leaves in the two subtrees & Exact $\C_{\T,\rm ex}(0.1)$ & Robust $\C_\T(0.1)$\\
\midrule
Two and two & 2.050433 & 2.015899\\
One and three & 2.048287 & 2.019758\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Gradient schedules from trees}\label{intro:gd}
With two leaves, the first round is a singleton in two ways or
a tie in one way. Thus $|\mathcal A_m|=2|\mathcal A_{m-1}|+
|\mathcal A_{m-2}|$ for $m\ge2$, with growth factor $1+\sqrt2$.
The correspondence with gradient descent holds on every tree.

Let $f$ range over differentiable convex functions on finite-dimensional
Euclidean spaces with $1$-Lipschitz gradient and a minimizer $x_\star$.
For a list $h$ of $n$ steps put
\[
 x_i=x_{i-1}-h_i\nabla f(x_{i-1}),\qquad
 \E_n(h)=\sup_{f,x_\star,x_0\ne x_\star}
 \frac{2(f(x_n)-f(x_\star))}{\|x_0-x_\star\|^2}.
\]
The scale of a list is one plus its sum. Start with empty lists at
the leaves. Inserting $1+XY/W$ between lists of scales $X,Y$ gives
scale $W$ if $W=X+Y+XY/W$, that is, $W=J_1(X,Y)$. The resulting
schedule $h(\T)$ has $n=N-1$ steps and scale $W_\T=W_1(\T;\mathbf1)$.
The symmetric composition rule~\cite{ZJ,GSW} gives
$\E_n(h(\T))\le\delta=(2W_\T-1)^{-1}$ by
\cite[Theorem~3 and Proposition~1]{GSW}, with child rates $1/X,1/Y$
(see also \cite{L1}). Equality follows already on
the line. Take $x_0=1$ and $f(t)=t^2/2$ for $|t|\le\delta$,
$f(t)=\delta|t|-\delta^2/2$ otherwise. Every step sees gradient
$\delta$ since $x_n=1-\delta(W_\T-1)=\delta W_\T\ge\delta$.
Hence $2f(x_n)=\delta$, and Theorem~\ref{price} gives
\begin{equation}\label{identity}
 \C_\T(1)=\C_{\T,\rm ex}(1)
 =\lim_{m\to\infty}\frac{\lp|\mathcal A_m|}{m}
 =\lp\!\left(\frac{1+\E_n(h(\T))^{-1}}{2}\right).
\end{equation}
Write $L=\lp N$, $p_s=\lp J_s(1,1)=\lp(1+2^{s/2})$ and $p=p_1$.
When $N$ is a power of two, the complete tree gives the Silver schedule~\cite{AP} and
$\F_\T(s)=p_sL$. A family attains the \emph{Silver rate} if
$\E_{N-1}(h(\T))=O(N^{-p})$. By \eqref{identity}, maximizing unit-price cost minimizes
worst-case error among these schedules. Changing $\ell$ leaves
the schedules fixed.

\para{Stability problem}
For which fixed $\ell>0$ does every sequence $\T_N\in\mathfrak T_N$ satisfy
\begin{equation}\label{question}
 M_N(\ell)-\C_{\T_N}(\ell)=O(1)
 \quad\Longrightarrow\quad M_N(1)-\C_{\T_N}(1)=O(1)?
\end{equation}
When this fails, how large can the loss at unit price be under the
same hypothesis?

\subsection{Optimal values and stability}
Bisection maximizes exact cost at every price
(Theorem~\ref{bisthm}), extending the unit-price result of
Liu, Chen, Jiang and Wang~\cite{LCJW}. For robust cost put
\[
 a_*=1-1/\sqrt2,\qquad P_\ell=p+(\ell-1)a_*,\qquad
 \crit=1-\frac{\sqrt2-p}{(\ln2)/\sqrt2-a_*}=0.276702\ldots .
\]
Set $D_\T^{\rm grad}=pL-\F_\T(1)$. By \eqref{identity}, the gradient
error is within constant factors of $N^{-p}2^{D_\T^{\rm grad}}$.
\begin{theorem}[Robust cost and gradient error]\label{main}
For each fixed $\ell>0$, as $N\to\infty$,
\begin{equation}\label{max}
 M_N(\ell)=
 \begin{cases}
 P_\ell L+O_\ell(1),&\ell\ge\crit,\\
 B_\ell L-\gamma_\ell\lp L+O_\ell(1),&0<\ell<\crit .
 \end{cases}
\end{equation}
Above and at the threshold $P_\ell L$ is an upper bound, attained
when $N$ is a power of two. Below it, $B_\ell>P_\ell$ and
$\gamma_\ell>0$. They are given in \eqref{coefficients}.
For every family with $M_N(\ell)-\C_\T(\ell)=O(1)$,
\begin{equation}\label{stab}
 D_\T^{\rm grad}=
 \begin{cases}
 O(1),&\ell>\crit,\\
 O(\sqrt L),&\ell=\crit,\\
 (p-x_\ell)L+O(\sqrt L),&0<\ell<\crit,\quad 1<x_\ell<p .
 \end{cases}
\end{equation}
For $\ell>\crit$ the Silver rate also implies bounded cost loss. At $\crit$ the order
$\sqrt L$ is attained. Constants may depend on $\ell$ and the cost gap.
\end{theorem}

Since $M_N(1)=pL+O(1)$, the unit-price loss in \eqref{question} is
$D_\T^{\rm grad}+O(1)$. Thus \eqref{question} holds exactly for
$\ell>\crit$. At $\ell=0.1$ near optimizers have gradient error
$N^{-x_\ell+o(1)}$ with $x_\ell\simeq1.19552<p\simeq1.27155$.

\subsection{Alternations}
Read linearly, changes of direction count alternations in search trees
and delimit runs in wavelet trees. Section~\ref{app} derives sharp
tail bounds from the same weighted count and applies them to uniform
permutations.

\section{Proof of the cost formulas}\label{sec:cost}

\subsection{Counting by the first round}
Let $P_m(X,Y)$ sum the weights of the possible root merges of $m$
items. A left item contributes $X$, a right item $Y$ and each tie
an additional factor $t=2^s-1$. Thus $P_0=1$, $P_1=X+Y$, and
\begin{equation}\label{round}
 P_m=(X+Y)P_{m-1}+tXY P_{m-2}\qquad (m\ge2).
\end{equation}
For $W=J_s(X,Y)$ the ratio $P_m/W^m$ for $m\ge2$ is a convex combination of
the previous two ratios. It stays between $(X+Y)/W$ and one.

To apply this calculation, condition on the root word $w$ with
$i$ zeros, $j$ ones and $k(w)$ adjacent pairs $01$. It specifies
the unique interleaving of the two child histories. Since each
possible tie contributes $1+t$ after summation,
\[
 Z_\T(m,s)=\sum_{w\in\{0,1\}^m}2^{sk(w)}Z_U(i,s)Z_V(j,s),
 \qquad P_m(X,Y)=\sum_{w\in\{0,1\}^m}2^{sk(w)}X^iY^j ,
\]
where $U,V$ are the subtrees. At a leaf $Z_\T(m,s)=1$, including
$m=0$. Inductively the two child factors are comparable to $X^i,Y^j$
with $X,Y$ their root values. Hence $Z_\T(m,s)\asymp_{\T,s}
W_s(\T;\mathbf1)^m$, proving \eqref{ft}. Giving a visit to leaf $i$
weight $w_i$ starts the induction at $w_i^m$ and gives growth factor
$W_s(\T;w)$. The function $\F_\T$ is convex as a limit of normalized
logarithms of exponential sums.

\subsection{Arbitrary side indices}
The fibre size controls how many symbols are needed for each history.
To obtain a wire bound we must also handle different alphabets for
different histories. We extend the block estimate of~\cite[Section~5]{L2},
based on the diagonal rank bound of~\cite{ATG}.

\begin{lemma}\label{side}
Suppose $n$ histories each have $d$ records, where $n,d$ may depend
on $m$. For any index $g$ injective on each fibre, every robust
representation of \eqref{target} on these records satisfies
$C_m\ge\lp n+\ell\lp d-o(m)$.
\end{lemma}
\begin{proof}
Color each side symbol independently and uniformly from $[d]$.
For each history the expected number of distinct colors is
$d(1-(1-1/d)^d)\ge d/2$. Fix a coloring $h$ for which the number
$D$ of distinct pairs $(\pi(r),h(g(r)))$ is at least $nd/2$.

At $c$ send $e_y$ to $\sigma_y$ and at $b$ send $e_y$ to
$\tau_y e_{h(y)}$, using independent uniform signs. The expected
squared norm of the transformed error equals $\|E_m\|_F^2=o(nd)$,
since all cross terms vanish. Fix signs achieving at most this bound
and correct the target signs at $a$, which knows $r$. Flatten with
$a$ against $(o,b)$.
Taking one row per distinct pair and the corresponding columns gives
an identity matrix of size $D$. Column selection here only exhibits
a minor of the flattening. All operations preserve integrality.

On this minor write $I_D=Z+2^z B+E$, where $z=z_m$ and $\|E\|_F^2=o(D)$.
On the kernel of $A=I_D-E$, $E$ is the identity, so
$k=\operatorname{rank} A\ge D-\|E\|_F^2=D-o(D)$.
If $r=\operatorname{rank} Z<k$, expand a nonzero $k$-minor of
$Z+2^zB$ by columns. At most $r$ columns from $Z$ occur in each
nonzero term. Hence the determinant is an integer multiple of
$2^{z(k-r)-b_m r}$. Hadamard's inequality gives
\[
 2^{z(k-r)-b_m r}\le|\det A_{I,J}|
 \le(\|A\|_F/\sqrt{k})^k=2^{o(D)}.
\]
Thus $r\ge D-o(D)$ since $b_m/z\to0$ and $z\ge1$.

The transformed $U_m$ has rank at least $r$ across $a\mid(o,b)$.
By subadditivity some summand has central rank at least $nd\,2^{-o(m)}$. Write $r_o\le n$ and $r_b\le d$ for
its flattening ranks at the outer sites. Its support on $(o,b)$
lies in a product of subspaces of these dimensions, so $r_or_b\ge
nd\,2^{-o(m)}$. Thus $r_o\ge n\,2^{-o(m)}$ and $r_b\ge d\,2^{-o(m)}$.
At any cut between $o$ and $a$, fixing the crossing wire labels
gives a product across the cut. Hence the crossing log dimensions
sum to at least $\lp r_o$. Between $a$ and $b$ the bound is
$\lp r_b$, as $c$ has been contracted. Integration gives
$C_m\ge\lp r_o+\ell\lp r_b\ge\lp n+\ell\lp d-o(m)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{price}]
For $g_*$ we build each block with a wire of dimension $N_k$ from
$o$ to $a$ and two of dimension $2^k$ along $a,c,b$, keeping equal
indices at $c$. For any $g$, project at $o,a$ onto the $N_k$ histories
with fibre size $2^k$ and their records. These projections are
orthogonal for distinct $k$ even if symbols are reused.
Lemma~\ref{side} applied to a most costly block gives the converse,
since $H_m(s)=\max_{k:N_k>0}L_{m,k}(s)$ tends to $\F_\T(s)$ by
\eqref{ft}.

For robust comparison retain the blocks with
$L_{m,k}(1)\ge H_m(1)-m^{-1/2}$. By \eqref{mass} the
others carry at most $(1+m(N-1))2^{-\sqrt m}$ of the squared norm.
For a retained line $L=L_{m,k}$ and $0<h<1$,
\[
 \frac{L(1)-H_m(1-h)}{h}\le\frac{k}{m}\le
 \frac{H_m(1+h)-L(1)}{h}.
\]
Let $m\to\infty$ and then $h\downarrow0$. By \eqref{ft} the retained
slopes converge uniformly to $\F_\T'(1)$. The retained blocks contain
a $1-o(1)$ fraction of all records, giving the probability assertion.
All retained costs
$L(\ell)=L(1)+(\ell-1)k/m$ converge to the second expression in
\eqref{tang}. Building these blocks for $g_*$ gives the upper bound. Conversely,
for any $g$ the same blocks have the same squared norms $N_k2^k$.
By orthogonality and averaging, some retained block has vanishing
relative error. Lemma~\ref{side} gives the lower bound.
\end{proof}

\para{Conditional entropy}
Let $R$ be uniform on $\mathcal A_m$ and $X=\pi(R)$. Given $X=x$,
the record is uniform on its fibre, so $H(R\mid X=x)=k(x)$ in bits.
Since $k(X)/m\le N-1$, convergence in probability gives
$H(R\mid X)/m\to\F_\T'(1)$. Since $H(X)+H(R\mid X)=\lp Z_\T(m,1)$,
the two terms in \eqref{tang} give
\[
 \C_\T(\ell)=\lim_{m\to\infty}\frac{H(X)+\ell H(R\mid X)}{m}.
\]

\para{Boundary conventions}
Write $k^\circ(x)$ for the count when each local word is read
cyclically, keeping its positions indexed. Allowing a tied pair
across each seam gives $0\le k^\circ(x)-k(x)\le N-1$. For a fixed
tree the weighted count changes by at most a factor $2^{s(N-1)}$.
Thus $\F_\T$ and its derivative are unchanged, and the same proof
gives both costs for the cyclic tensor. Breaking ties right first
also leaves the rates unchanged, since cyclic $01$ and $10$ counts agree.
The intermediate site $c$ can be omitted by using one wire from
$a$ to $b$ and dropping the contraction at $c$ in Lemma~\ref{side}.

\section{Exact optimization at finite size}\label{bisect}

For the gradient join $J_1$, Liu, Chen, Jiang and Wang~\cite[Theorems~3.1--3.2]{LCJW}
proved that recursive bisection is optimal and classified all ties.
We extend their conclusion to the whole family $J_s$. It suffices to compare two of the three pairings
in their four-point inequality.

\begin{theorem}[Simultaneous optimality]\label{bisthm}
For every $N$ the same trees maximize $\C_{\T,\rm ex}(s)$ for every
$s>0$. At each internal vertex the two child leaf counts must be
equal or, in either order, $2^j m$ and $2^j(m+1)$ for integers
$j\ge0$, $m\ge1$. These conditions suffice.
In particular, splitting each count into its two nearest halves is optimal.
\end{theorem}

\begin{proof}
Fix $s>0$. Put $J=J_s$, $k=2^s-1$, $r=J(1,1)=1+\sqrt{1+k}$
and $J(0,x)=x$. We first show that for $0\le a\le b\le c\le d$,
$b>0$,
\begin{equation}\label{outerpair}
 F:=J(J(a,b),J(c,d))\le J(J(a,d),J(b,c))=:G .
\end{equation}

\emph{Reduction to a repeated input.}
Put $R(x,y)=J_y(x,y)/J_x(x,y)=(J+kx)/(J+ky)$ for $0\le x\le y$, $y>0$.
Differentiating \eqref{join} gives
\[
 \ln R(x,y)=\phi(\ln(y/x))-\ln(y/x),\qquad
 \phi(t)=2\operatorname{arsinh}\!\left(\frac{\sinh(t/2)}{\sqrt{1+k}}\right)
 \quad(x>0).
\]
Since $\phi'(t)=\cosh(t/2)/\sqrt{\cosh^2(t/2)+k}$ increases strictly
for $t>0$ and $\phi(0)=0$, $\phi$ is strictly superadditive on positive
arguments. Thus if $a<b$ and $c<d$, the chain rule gives
\[
 \frac{G_b}{G_a}\frac{G_d}{G_c}
 =\frac{R(a,d)}{R(b,c)}>R(a,b)R(c,d).
\]
For $a=0$ use $R(0,y)=1/(1+k)$ and $R(c,d)<1$.
Hold $J(a,b)$ and $J(c,d)$ fixed and minimize $G$ by allowing each
pair to move within its original closed interval. A minimum exists.
If both pairs are unequal, one ratio on the left exceeds its counterpart.
For example, if $G_b/G_a>R(a,b)$, decreasing $b$ and increasing $a$
along $da=-R(a,b)\,db$ decreases $G$. Hence at a minimum one pair is
equal, and \eqref{outerpair} will be strict if both original pairs were unequal.

\emph{The repeated pair.}
By homogeneity let this pair be $1,1$ and the other $x,y$, both on the
same side of $1$. Set $X=J(1,x)$, $Y=J(1,y)$, $V=J(X,Y)>r$ and
$Z=V(V-r)/(V+kr)$, so $J(r,Z)=V$. Substituting
$x=X(X-1)/(X+k)$ and likewise for $y$, then using
$k=r(r-2)$ and $V^2=(X+Y)V+kXY$, gives
\[
 (X+k)(Y+k)\bigl[Z^2-(x+y)Z-kxy\bigr]
 =\frac{V^2(r-1)^3}{(V+kr)^2}\,[r(X+Y)-2V](X-r)(Y-r).
\]
One way to see the factors is to fix $V$ and eliminate $XY$ using
$kXY=V^2-V(X+Y)$. The left side is quadratic in $X+Y$ and vanishes
at $2V/r$ and $r+Z$, corresponding to $X=Y$ and $X=r$.
The last two factors have the same sign, and $2V\le r(X+Y)$ by
$4XY\le(X+Y)^2$. Hence $Z\ge J(x,y)$, proving \eqref{outerpair}.
Equality holds exactly when $x=y$ or one of $x,y$ equals $1$.

\emph{Bisection.}
Following~\cite[Section~3.1]{LCJW}, set $w_0=0$, $w_1=1$ and
$w_n=J(w_{\lfloor n/2\rfloor},w_{\lceil n/2\rceil})$ for $n\ge2$.
This sequence increases strictly by induction. We prove
$J(w_i,w_j)\le w_{i+j}$ by induction on $i+j$.
Zero or equal indices are immediate. For $0<i<j$, bisect each index,
using $1=0+1$ if needed. The four indices are in nondecreasing order.
Pair the extremes by \eqref{outerpair}. The new pairs have sums
$\lfloor(i+j)/2\rfloor$ and $\lceil(i+j)/2\rceil$, so induction finishes
the comparison. For unequal odd indices the comparison is strict.
For opposite parities it is strict unless $j=i+1$, which gives equality
by definition. Two even indices reduce by $w_{2n}=rw_n$.
This gives exactly the stated ties. Strict monotonicity of $J$ forces
each subtree to be optimal, and \eqref{tang} gives the result.
\end{proof}

\section{Entropy and the loss from unequal splits}\label{sec:entropy}

A turn has two contributions to its cost. One measures how unpredictable
the next direction is given the previous one. The other counts changes
of direction. For probability vectors write
\[
 H(P)=-\sum_iP_i\lp P_i,\qquad h(u)=H(1-u,u),\qquad
 \Dkl(P\Vert Q)=\sum_iP_i\lp(P_i/Q_i)
\]
with zero-mass terms omitted.

\subsection{The entropy of successive turns}
Consider a stationary binary chain with probability $u$ of a one.
Both $01$ and $10$ have the same probability $a$. The conditional
entropy of the next bit and its reward at price $s$ give
\begin{equation}\label{gs}
 b(u,a)=(1-u)h\!\left(\frac a{1-u}\right)+u h\!\left(\frac au\right),
 \qquad g_s(u)=\max_{0\le a\le\min(u,1-u)}\{b(u,a)+sa\}.
\end{equation}
At the endpoints use continuous limits. The three possible rounds in
\eqref{round} are the tiles $0,1,01$ of~\cite{L1}. Here $a$ is the
frequency of possible ties, whether or not the two items were tied.

\begin{lemma}[Local variational formula]\label{tile}
For $s>0$ and $X,Y>0$,
\begin{equation}\label{var}
 \lp J_s(X,Y)=\max_{0\le u\le1}
 \{(1-u)\lp X+u\lp Y+g_s(u)\}.
\end{equation}
The maximizer is unique and interior. Moreover
\begin{equation}\label{gsbound}
 g_s(u)\le h(u)+4(p_s-1)u(1-u)\le p_s h(u).
\end{equation}
For $0<u<1$ the last bound is attained exactly at $u=1/2$.
\end{lemma}
\begin{proof}
Put $W=J_s(X,Y)$ and form the transition matrix
\[
 Q=\begin{pmatrix} X/W&1-X/W\\1-Y/W&Y/W\end{pmatrix}.
\]
The quadratic equation for $W$ reads $Q_{01}Q_{10}=2^sQ_{00}Q_{11}$.
For any stationary chain with law $\nu=(1-u,u)$ and transition
matrix $P$, expansion gives
\[
 \lp W-(1-u)\lp X-u\lp Y-b(u,a)-sa
 =\sum_{i=0}^1\nu_i\Dkl(P_{i\cdot}\Vert Q_{i\cdot}).
\]
Zero divergence requires $P=Q$ with its unique stationary law, proving
\eqref{var}. Conversely any interior $u$ arises with $W=1$.
Indeed the maximizing $a=a_s(u)$ in \eqref{gs} satisfies
$2^s(u-a)(1-u-a)=a^2$ by differentiation. Take
$X=1-a/(1-u)$ and $Y=1-a/u$.

With $v=u(1-u)$, the same equation gives
\begin{equation}\label{tilt}
 \partial_s g_s(u)=a_s(u)
 =\frac{2v}{1+\sqrt{1-4(1-2^{-s})v}}\le4v\,p'_s .
\end{equation}
Here $v\le1/4$ and $p'_s=1/(2(1+2^{-s/2}))$.
Integrate from $s=0$, where $a_0=v$, $g_0=h$ and $p_0=1$.
Finally, writing $x=1-2u$ gives
\[
 1-h(u)=\frac1{\ln2}\sum_{j\ge1}\frac{x^{2j}}{(2j)(2j-1)}
 \le x^2
\]
since the coefficients sum to one. Strictness follows for
$0<|x|<1$, and $g_s(1/2)=p_s$ by symmetry in \eqref{var}.
\end{proof}

\subsection{The chain rule on a tree}
Return to the tree with positive leaf weights $w_i$.
A law $\pi$ on leaves reaches a vertex $v$ with
probability $\pi_v$ and turns right there with conditional probability
$u_v$. Ignore zeros of $\pi_v$. Sums over $v$ run over internal vertices.
The chain rule, obtained by factoring each leaf probability along its path, gives $H(\pi)=\sum_v\pi_v h(u_v)$.

\begin{theorem}[Exact entropy deficit]\label{power}
Put $B=\sum_i w_i^{1/p_s}$, $\mu_i=w_i^{1/p_s}/B$ and
$\delta_s(u)=p_s h(u)-g_s(u)$. Then
\begin{equation}\label{deficit}
 p_s\lp B-\lp W_s(\T;w)
 =\min_{\pi}\left[p_s\Dkl(\pi\Vert\mu)+\sum_v\pi_v\delta_s(u_v)\right].
\end{equation}
In particular $W_s(\T;w)\le B^{p_s}$, with equality exactly when
$\mu_i=2^{-d_i}$ at every leaf of depth $d_i$.
\end{theorem}
\begin{proof}
Iterate \eqref{var}. Every family of branch probabilities induces a
leaf law, and every leaf law is obtained this way. Hence
\begin{equation}\label{treevar}
 \lp W_s(\T;w)=
 \max_\pi\left[\sum_i\pi_i\lp w_i+\sum_v\pi_v g_s(u_v)\right].
\end{equation}
Substitute $g_s=p_s h-\delta_s$ and use the chain rule. Both terms
in \eqref{deficit} must vanish for equality. This requires $\pi=\mu$,
which has full support, and every split fair. Following the path to
leaf $i$ gives the depth condition, which conversely suffices.
\end{proof}

For two leaves at $s=1$ the upper bound recovers the power inequality in
\cite[Eq.~(20)]{Bell}. The identity also measures stability.
With unit leaves a loss of at most
$\xi$ bits forces the maximizing $\pi$ to have
$\Dkl(\pi\Vert\mathrm{Unif})\le\xi/p_s$ and
\[
 \sum_v\pi_v\{h(u_v)-4u_v(1-u_v)\}\le\xi/(p_s-1).
\]
Thus the loss separates into nonuniform use of leaves and the cost of
unequal conditional splits. A split reached very rarely carries little weight.

\section{Branch probabilities and the critical price}\label{phase}
Sections~\ref{phase}--\ref{construct} use unit leaf weights. We first determine
the best cost per bit without a constraint on the number of leaves.
Sections~\ref{converse} and~\ref{construct} quantify the loss when the
leaf count is prescribed.

\subsection{A curve of two local quantities}
From \eqref{tilt}, $a_s=\partial_s g_s$. Differentiating twice in $u$
and integrating in $s$ gives
\begin{equation}\label{curvature}
 z_s(u):=\frac{g_s''(u)}{h''(u)}
 =\bigl(1-4(1-2^{-s})u(1-u)\bigr)^{-1/2}\in[1,2^{s/2}].
\end{equation}
Indeed both sides are one at $s=0$ and their $s$-derivatives equal
$2(\ln2)2^{-s}u(1-u)z_s(u)^3$ with $z_s$ given by the right side.
For $0<u\le1/2$ define
\[
 X(u)=g_1(u)/h(u),\qquad Y(u)=a_1(u)/h(u),\qquad
 a_*=p'_1=1-1/\sqrt2.
\]
The curve extends from $(1,0)$ at $u=0$ to $(p,a_*)$ at $u=1/2$.

\begin{lemma}[Shape of the curve]\label{shape}
$X'(u)>0$ on $(0,1/2)$. The function $\psi$ given by
$\psi(X(u))=Y(u)$ has $\psi''>0$ on $(1,p)$ and
\[
 \psi'(1+)=1,\qquad
 \psi'(p-)=\frac{(\ln2)/\sqrt2-a_*}{\sqrt2-p}=\frac1{1-\crit}.
\]
\end{lemma}
\begin{proof}
Since $g_1',h'$ vanish at $1/2$, the ratio $g_1'/h'$ is an average
of the increasing $z_1$ over $[u,1/2]$ with weight $-h''$.
It increases strictly. Its average over $[0,u]$ with weight $h'$
is $X(u)$, so $X'(u)>0$.
As $u\downarrow0$, \eqref{tilt} gives $a_s(u)=u+O(u^2)$ uniformly
for $0\le s\le1$, whence $g_1(u)=h(u)+u+O(u^2)$. This gives the
slope at $1$. Second-order expansion at $1/2$ gives the other slope,
using $a_1''/h''=(\ln2)(z_1^3-z_1)/2$.

If $\psi''$ vanished at an interior point, the tangent line there
would give constants $\alpha,\beta$ such that
$D=a_1-\alpha g_1-\beta h$ vanishes together with its first two
derivatives at some $u\in(0,1/2)$. Since $D(0)=D'(1/2)=0$,
Rolle's theorem would give two more zeros of $D''$, one on each
side of $u$. Yet $D''/h''=(\ln2)(z_1^3-z_1)/2-\alpha z_1-\beta$
is strictly convex in $z_1$. Hence $\psi''$ has constant nonzero
sign. The endpoint slopes give the sign.
\end{proof}

\subsection{The cost per bit}
Let $\pi$ maximize \eqref{treevar} at $s=1$. Each conditional probability
is interior by Lemma~\ref{tile}. Keeping $\pi$ fixed gives a smooth
lower bound touching $\F_\T$ at $1$, hence with the same derivative.
Put
\begin{equation}\label{Rdef}
 G_\ell=g_1+(\ell-1)a_1,\qquad
 \frac{G_\ell''}{h''}=R_\ell(z_1),\qquad
 R_\ell(z)=z+(\ell-1)\frac{\ln2}{2}(z^3-z).
\end{equation}
Thus $G_\ell(u)=b(u,a_1(u))+\ell a_1(u)$. Exact comparison optimizes
the transition frequency at the quoted price. Robust comparison
charges that price for the frequency selected at unit price.
With $B_\ell=\max_{0\le u\le1/2}G_\ell(u)/h(u)$, taking the limiting
value at zero, \eqref{tang} gives
\begin{equation}\label{pricechain}
 \C_\T(\ell)=\sum_v\pi_v G_\ell(u_v)
             \le B_\ell H(\pi)\le B_\ell L,\qquad L=\lp N .
\end{equation}
The ratio to maximize is $x+(\ell-1)\psi(x)$ on $[1,p]$.
For $\ell\ge1$ it increases. For $0<\ell<1$ it is strictly concave,
with derivative $\ell$ at $1$ and $(\ell-\crit)/(1-\crit)$ at $p$.
Thus the unique maximizer on the half-interval is $\theta_\ell=1/2$
for $\ell\ge\crit$, and otherwise it is the unique interior solution
of $\psi'(X(\theta_\ell))=1/(1-\ell)$. See Figure~\ref{fig:threshold}.
In the latter case $B_\ell>P_\ell$, and with $\theta=\theta_\ell$,
\begin{equation}\label{curved}
 B_\ell h(u)-G_\ell(u)\ \ge\ c_\ell h(u)(u-\theta)^2
 \quad(0\le u\le1/2),\qquad R_\ell(z_1(\theta))>B_\ell .
\end{equation}
Indeed the ratio has strictly negative second derivative at $\theta$
by Lemma~\ref{shape}. This gives both claims locally, and compactness
gives the bound away from $\theta$ since $B_\ell>1$. Thus the constants
in Theorem~\ref{main} for $0<\ell<\crit$ are
\begin{equation}\label{coefficients}
 B_\ell=\frac{G_\ell(\theta)}{h(\theta)},\quad
 \gamma_\ell=\frac{R_\ell(z_1(\theta))-B_\ell}{2},\quad
 x_\ell=X(\theta).
\end{equation}
For example, at $\ell=0.1$ we find $\theta\simeq0.096768$,
$B_\ell\simeq1.015779$ and $\gamma_\ell\simeq0.006159$, to six
decimal places.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=4.9cm,y=2.28cm,font=\footnotesize]
\draw[->] (0,0)--(1.085,0) node[right] {$u$};
\draw[->] (0,0)--(0,1.21);
\node at (.5,1.24) {$\ell=0.1$};
\node[left] at (0,1) {$1.0158$};
\node[left] at (0,0) {$1$};
\foreach \x/\l in {0/0,.5/{1/2},1/1}{
 \draw (\x,0)--(\x,-.035) node[below] {$\l$};}
\draw[densely dotted] (0,1)--(1,1);
\draw[gray,dashed] (.5,0)--(.5,0.50381);
\draw[thick,line join=round] plot coordinates {
(0.00000,0.00000) (0.00001,0.35106) (0.00048,0.50719) (0.00190,0.60167) (0.00428,0.67295)
(0.00760,0.73219) (0.01185,0.78320) (0.01704,0.82764) (0.02314,0.86640) (0.03015,0.89994)
(0.03806,0.92850) (0.04685,0.95220) (0.05649,0.97113) (0.06699,0.98530) (0.07830,0.99472)
(0.09042,0.99942) (0.09677,1.00000) (0.10332,0.99942) (0.11698,0.99477) (0.13136,0.98559)
(0.14645,0.97199) (0.16220,0.95417) (0.17861,0.93238) (0.19562,0.90695) (0.21321,0.87826)
(0.23135,0.84679) (0.25000,0.81309) (0.26913,0.77778) (0.28869,0.74157) (0.30866,0.70522)
(0.32899,0.66954) (0.34965,0.63539) (0.37059,0.60360) (0.39178,0.57502) (0.41318,0.55042)
(0.43474,0.53049) (0.45642,0.51582) (0.47819,0.50683) (0.50000,0.50381) (0.52181,0.50683)
(0.54358,0.51582) (0.56526,0.53049) (0.58682,0.55042) (0.60822,0.57502) (0.62941,0.60360)
(0.65035,0.63539) (0.67101,0.66954) (0.69134,0.70522) (0.71131,0.74157) (0.73087,0.77778)
(0.75000,0.81309) (0.76865,0.84679) (0.78679,0.87826) (0.80438,0.90695) (0.82139,0.93238)
(0.83780,0.95417) (0.85355,0.97199) (0.86864,0.98559) (0.88302,0.99477) (0.89668,0.99942)
(0.90323,1.00000) (0.90958,0.99942) (0.92170,0.99472) (0.93301,0.98530) (0.94351,0.97113)
(0.95315,0.95220) (0.96194,0.92850) (0.96985,0.89994) (0.97686,0.86640) (0.98296,0.82764)
(0.98815,0.78320) (0.99240,0.73219) (0.99572,0.67295) (0.99810,0.60167) (0.99952,0.50719)
(0.99999,0.35106) (1.00000,0.00000)
};
\fill (0.09677,1) circle (1.7pt);\fill (.90323,1) circle (1.7pt);
\draw[fill=white] (.5,0.50381) circle (1.6pt);
\end{tikzpicture}\qquad
\begin{tikzpicture}[x=4.9cm,y=2.28cm,font=\footnotesize]
\draw[->] (0,0)--(1.085,0) node[right] {$u$};
\draw[->] (0,0)--(0,1.21);
\node at (.5,1.24) {$\ell=1$};
\node[left] at (0,1) {$1.2716$};
\node[left] at (0,0) {$1$};
\foreach \x/\l in {0/0,.5/{1/2},1/1}{
 \draw (\x,0)--(\x,-.035) node[below] {$\l$};}
\draw[densely dotted] (0,1)--(1,1);
\draw[gray,dashed] (.5,0)--(.5,1.00000);
\draw[thick,line join=round] plot coordinates {
(0.00000,0.00000) (0.00001,0.20399) (0.00048,0.29499) (0.00190,0.35093) (0.00428,0.39438)
(0.00760,0.43199) (0.01185,0.46610) (0.01704,0.49783) (0.02314,0.52780) (0.03015,0.55641)
(0.03806,0.58388) (0.04685,0.61040) (0.05649,0.63605) (0.06699,0.66094) (0.07830,0.68509)
(0.09042,0.70854) (0.10332,0.73130) (0.11698,0.75338) (0.13136,0.77477) (0.14645,0.79544)
(0.16220,0.81539) (0.17861,0.83456) (0.19562,0.85293) (0.21321,0.87047) (0.23135,0.88711)
(0.25000,0.90282) (0.26913,0.91754) (0.28869,0.93122) (0.30866,0.94381) (0.32899,0.95526)
(0.34965,0.96550) (0.37059,0.97449) (0.39178,0.98219) (0.41318,0.98855) (0.43474,0.99354)
(0.45642,0.99712) (0.47819,0.99928) (0.50000,1.00000) (0.50000,1.00000) (0.52181,0.99928)
(0.54358,0.99712) (0.56526,0.99354) (0.58682,0.98855) (0.60822,0.98219) (0.62941,0.97449)
(0.65035,0.96550) (0.67101,0.95526) (0.69134,0.94381) (0.71131,0.93122) (0.73087,0.91754)
(0.75000,0.90282) (0.76865,0.88711) (0.78679,0.87047) (0.80438,0.85293) (0.82139,0.83456)
(0.83780,0.81539) (0.85355,0.79544) (0.86864,0.77477) (0.88302,0.75338) (0.89668,0.73130)
(0.90958,0.70854) (0.92170,0.68509) (0.93301,0.66094) (0.94351,0.63605) (0.95315,0.61040)
(0.96194,0.58388) (0.96985,0.55641) (0.97686,0.52780) (0.98296,0.49783) (0.98815,0.46610)
(0.99240,0.43199) (0.99572,0.39438) (0.99810,0.35093) (0.99952,0.29499) (0.99999,0.20399)
(1.00000,0.00000)
};
\fill (0.5,1) circle (1.7pt);
\end{tikzpicture}
\caption{Robust cost per bit $G_\ell(u)/h(u)$ versus the probability of
turning right. At $\ell=0.1$ the maxima lie near $0.097$ and $0.903$.
At $\ell=1$ the unique maximum is $p$ at $1/2$. The two panels use
different vertical scales.}
\label{fig:threshold}
\end{figure}

\subsection{Consequences for gradient descent}\label{gradientsection}
For a fixed tree the coefficient of $\ell-1$ in the robust cost is
$\F_\T'(1)$. Its possible range is determined by the gradient error.
\begin{theorem}[The attainable region]\label{region}
Let $x=\F_\T(1)/L$ and $y=\F_\T'(1)/L$. Every tree on $N\ge2$ leaves
satisfies
\begin{equation}\label{regionineq}
        1\le x\le p,\qquad \psi(x)\le y\le (a_*/p)x .
\end{equation}
Each point is realized in the limit by choosing one tree for each $N$.
\end{theorem}
\begin{proof}
The bounds on $x$ follow from $J_1(X,Y)\ge X+Y$ and \eqref{deficit}.
The pair $(x,y)$ is a weighted sum of points $(X(u_v),Y(u_v))$,
after reflecting larger probabilities, with weights
$\pi_v h(u_v)/L$ totaling $r=H(\pi)/L\le1$. Convexity gives
$x\psi'(x)-\psi(x)\ge\psi'(x)>0$ since $\psi(1)=0$. Thus
$\psi(x)/x$ increases, so $Y\le a_* X/p$ on the curve.
Jensen's inequality now yields $y\ge r\psi(x/r)\ge\psi(x)$.

For $0<u\le1/2$ the trees of Theorem~\ref{type} realize
$(X(u),Y(u))$ in the limit by \eqref{typeexact}--\eqref{typerob}.
A comb, which joins one leaf at a time, realizes $(1,0)$ since
$N\le W_s\le1+2^s(N-1)$ by $J_s(X,1)\le X+2^s$, and convexity
bounds $\F_\T'(1)$ by $\F_\T(2)-\F_\T(1)$.

For any remaining point choose $t=X(u)\in[x,p]$ with
$\psi(t)/t=y/x$ and set $r=x/t<1$. Join a type tree $U$ on
$\lfloor 2^{rL+\sqrt L}\rfloor$ leaves to a comb $V$ on the rest.
By Theorem~\ref{type},
$\F_U(1)=xL+t\sqrt L+O(\lp L)$ while $\F_V(1)\le L+1$.
The extra $\sqrt L$ ensures $W_V/W_U\to0$ even at $x=1$. Thus
$\F_\T(1)=\F_U(1)+o(1)$ and the stationary probability $q$ of
turning to $V$ tends to zero by Lemma~\ref{tile}. Differentiating
\eqref{var} at the maximizing split gives
$\F_\T'(1)=(1-q)\F_U'(1)+q\F_V'(1)+a_1(q)$.
Division by $L$ gives $rY(u)=y$.
\end{proof}

Put $D=D_\T^{\rm grad}$ and $E_\ell=P_\ell L-\C_\T(\ell)$.
The tangent to $\psi$ at $p$ gives
$0\le a_*L-\F_\T'(1)\le D/(1-\crit)$.
Hence $E_\ell\asymp_\ell D$ for $\ell>\crit$ and
$|E_\ell|\lesssim_\ell D$ at every price.
A recursively bisected tree contains $\lfloor L\rfloor$ full levels,
so $D\le p$. This proves \eqref{max} for $\ell\ge\crit$ and the
first line of \eqref{stab} in both directions.

\subsection{The critical price}
At $\ell=\crit$ the first derivative at the endpoint vanishes. More
precisely, for $t=1/2-u$ on $0\le u\le1/2$,
\begin{equation}\label{critical}
 ph-g_1\asymp h t^2,\qquad P_{\crit} h-G_{\crit}\asymp h t^4 .
\end{equation}
Indeed $z_1=\sqrt2-2\sqrt2\,t^2+O(t^4)$,
$R_{\crit}(\sqrt2)=P_{\crit}$ and
$R_{\crit}'(\sqrt2)=1-5(1-\crit)(\ln2)/2<0$.
Integrating the second derivatives in \eqref{curvature} and
\eqref{Rdef} twice gives leading terms
$2(\sqrt2-p)t^2/\ln2$ and $-2\sqrt2 R_{\crit}'(\sqrt2)t^4/(3\ln2)$.
Away from the center the ratios to $h$ are strictly positive,
including their limits at zero. This proves \eqref{critical}.

Write $K=L-H(\pi)$ and $t_v=|1/2-u_v|$. By \eqref{pricechain},
\[
 D\asymp K+\sum_v\pi_v h(u_v)t_v^2,\qquad
 E_{\crit}\asymp K+\sum_v\pi_v h(u_v)t_v^4 .
\]
Cauchy--Schwarz gives $D^2\lesssim L E_{\crit}$. This proves the critical
bound in \eqref{stab}. Section~\ref{construct} shows sharpness.

\section{The loss on an arbitrary tree}\label{converse}
Fix $0<\ell<\crit$. In this section write
$\theta=\theta_\ell$, $B=B_\ell$, $G=G_\ell$, $g=g_1$ and
$x_*=x_\ell=g(\theta)/h(\theta)$. Use the maximizing leaf law $\pi$ at unit
price. By exchanging children we can assume $0<u_v\le 1/2$.
Put $\delta=Bh-G$. Expectations refer to a random path under $\pi$.
The loss splits exactly as
\begin{equation}\label{loss}
 B L-\C_\T(\ell)
 = B\Dkl(\pi\Vert\mathrm{Unif})+\mathbb E\sum_v\delta(u_v),
 \qquad L=\lp N,
\end{equation}
where the sum is over visited internal vertices. The first term penalizes nonuniform use of the leaves.
The second penalizes turns away from the optimal bias.

\subsection{Two sums on one path}
At a vertex of right probability $u$ let $b$ be the next bit, and put
\[
 A_f=f(u)+(b-u)f'(u),\qquad A=A_g,\qquad Y=A/x_*-A_h .
\]
Both $A_g$ and $A_h$ are nonnegative by concavity. The information
$A_h$ is minus the log probability of this turn. By \eqref{var},
$g'(u)=\lp(w_{\rm left}/w_{\rm right})$ for the two child values,
so $A$ is the log ratio of the parent value to the chosen child value.
Thus every path to leaf $i$ satisfies
\[
 \sum A=\F_\T(1),\qquad \sum A_h=-\lp\pi_i.
\]
At the preferred bias $u=\theta$, the difference $Y$ has zero mean
but positive variance. A nearly uniform leaf law has to control the
accumulation of this fluctuation. We quantify its cost below.

Write $w_v$ for the unit-price value at $v$.
For a large constant $t_0$ introduce
\[
 t=t_0+\lp w_v,\qquad x=\lp(N\pi_v)-(\lp w_v)/x_* .
\]
One turn sends $(t,x)$ to $(t-A,x+Y)$ with $t-A\ge t_0$. With conditional expectations
at this vertex, put
\[
 \mu(u)=\mathbb E Y=g(u)/x_*-h(u),\qquad
 \lambda=\mu'(\theta)>0,\qquad a=\tfrac12\delta''(\theta)>0 .
\]
Indeed $\lambda=h(\theta)X'(\theta)/x_*$, and $a>0$ by \eqref{curved}.
In particular $\mathbb E_\theta Y^2=\theta(1-\theta)\lambda^2$. Set
\begin{equation}\label{natcoeff}
 c=a\theta(1-\theta)=\frac{R_\ell(z_1(\theta))-B}{2\ln 2}.
\end{equation}

\subsection{The size of the deviations}
For $q\ge2$ put $\mathcal M_q(\T)=\sum_v\pi_v h(u_v)|u_v-\theta|^q$,
using the smaller branch probability throughout this section.
The logarithmic correction has a local interpretation.

\begin{theorem}[Fluctuation law]\label{fluct}
Let $e=M_N(\ell)-\C_\T(\ell)$. For every fixed $q>2$,
\begin{align}
 \mathcal M_2(\T)&=\theta(1-\theta)h(\theta)\ln L+O_\ell(1+e),\label{second}\\
 \mathcal M_q(\T)+\Dkl(\pi\Vert\mathrm{Unif})+
 \frac{(\F_\T(1)-x_*L)^2}{L}&=O_{\ell,q}(1+e).\label{higher}
\end{align}
\end{theorem}
In particular, for bounded $e$ only a bounded amount of entropy comes
from splits a fixed distance from $\theta$. Yet the squared deviations
accumulate without bound.

\begin{lemma}[One-step estimate]\label{potential}
Fix $2<q\le3$. For suitable $K>0$ and $0<\eta<B$ set
\[
 \kappa=\frac{\lambda^2}{4ag(\theta)},\qquad
 H_0(v)=\kappa v^2+K|v|^q,\qquad
 V(t,x)=\max_{|v|\le\eta}\{vx-tH_0(v)\}.
\]
For $t_0$ large enough, at every internal vertex and some $b_0>0$,
\begin{equation}\label{onestep}
 \delta(u)+\mathbb E[V(t-A,x+Y)-V(t,x)]
 \ge c\,\mathbb E\ln\frac{t}{t-A}
       +b_0 h(u)|u-\theta|^q-C\frac{g(u)}{t^{q/2}} .
\end{equation}
\end{lemma}
\begin{proof}
Let $v$ attain the maximum at $(t,x)$. Keeping this slope after
the turn gives the lower bound $T=\delta+v\mu+gH_0(v)$.
The coefficient $\kappa$ completes a square. With $s=u-\theta$,
\[
 T=a(s+\lambda v/(2a))^2+K g(u)|v|^q
    +O\bigl(|s+\lambda v/(2a)|^3+|v|^3\bigr).
\]
The error is independent of $K$. Near $\theta$, absorb the first
cubic into the square and the second into $K g|v|^q$ by choosing
$K$ large. Thus $T\gtrsim |s|^q+|v|^q$ locally for small $\eta$.
Elsewhere $T\gtrsim h$ by \eqref{curved} and $|\mu|+g=O(h)$ after
shrinking $\eta$. Since $\mathbb E\ln(t/(t-A))\le g(u)/t_0$,
half this lower bound suffices for the logarithm outside the
neighborhood and also inside it when $|v|\ge\eta/2$.

In the remaining case $A,Y$ are bounded and $x=tH_0'(v)$.
After seeing the turn try the slope $v+d$ with $d=Y/(2\kappa t)$,
which is admissible for large $t_0$. The gain over keeping $v$ is
\begin{align*}
 &d(x+Y)-(t-A)(H_0(v+d)-H_0(v))\\
 &\qquad\ge\frac{Y^2}{4\kappa t}
       -O\bigl(|v|^{q-2}/t+t^{1-q}\bigr).
\end{align*}
Indeed $dY-t\kappa d^2=Y^2/(4\kappa t)$, the nonlinear remainder
from $|v|^q$ is $O(t d^2(|v|+|d|)^{q-2})$, and
$A dH_0'(v)=O(|v|/t)$.
Now $\mathbb E_\theta Y^2/(4\kappa)=cg(\theta)$, so the expected
leading term is $c\,\mathbb E\ln(t/(t-A))+O(|s|/t+t^{-2})$.
Half the bound on $T$ absorbs these errors up to $O(t^{-q/2})$,
since $\sup_{z\ge0}(Cz^{q-2}/t-c_1z^q)=O(t^{-q/2})$ for $c_1>0$.
Here $g$ is bounded below. The remaining half gives the claimed drift.
\end{proof}

\begin{proof}[Converse and proof of Theorem~\ref{fluct}]
Summing the one-step estimate costs a bounded remainder precisely
because $q>2$. Replace $g$ by the conditional mean of $A$ and use
$\sum A/t^{q/2}\le\int_{t_0}^\infty r^{-q/2}\,dr$ on each path.
At a leaf put $Z=\lp(N\pi_i)$. Since $\mathbb E2^{-Z}=1$,
$\mathbb E V(t_0,Z)\le\eta\mathbb E|Z|\le
\eta\Dkl(\pi\Vert\mathrm{Unif})+2\eta/\ln2$.
At the root, $V(t,x)\gtrsim\min(x^2/t,|x|)$ by $H_0(v)\le C v^2$
and clipping $x/(2Ct)$ to $[-\eta,\eta]$. As $L\le\F_\T(1)\le pL$,
telescoping \eqref{onestep} in \eqref{loss} gives, for some $b_1>0$,
\begin{equation}\label{excess}
 BL-\C_\T(\ell)\ge c\ln L+b_1\left[
 \Dkl(\pi\Vert\mathrm{Unif})+\mathcal M_q(\T)+
 \frac{(\F_\T(1)-x_*L)^2}{L}\right]-O_{\ell,q}(1).
\end{equation}
The construction in Section~\ref{construct} matches $c\ln L$ up to
$O_\ell(1)$ independently of this argument. This yields \eqref{higher}
and the last line of \eqref{stab}, using $\mathcal M_q\le \mathcal M_3$ for $q>3$.
Finally, $\delta/h=(a/h(\theta))s^2+O_\ell(|s|^3)$ for $s=u-\theta$,
uniformly by continuity away from $\theta$. Substitute in \eqref{loss}
and use \eqref{higher} at $q=3$. Since $c=a\theta(1-\theta)$,
this gives \eqref{second}.
\end{proof}

\section{Trees of a fixed composition}\label{construct}
We now attain the bound up to $O_\ell(1)$ for every large $N$. A constant-composition
code fixes the number of ones in every word~\cite{SB}. For a biased
binary alphabet this constraint costs about half a logarithm in the
word length, as in fixed-length distribution matching~\cite{SG}.
Here paths in competing trees can have arbitrary lengths. The converse
in Section~\ref{converse} shows why even that freedom cannot remove the
loss. To match its coefficient we must control the path law chosen by
the tree itself.

\begin{theorem}[Cost of a type class]\label{type}
Fix $0<\theta\le1/2$. Take any $N$ distinct words of length $d$ with
$k=\lfloor d\theta\rfloor$ ones, where $d$ is the least integer for
which $\binom dk\ge N$. Form the prefix tree and suppress all forced
turns. For fixed $s,\ell>0$, uniformly for $\theta$ in compact
subintervals of $(0,1/2]$, as $N\to\infty$,
\begin{align}
 \F_\T(s)&=d g_s(\theta)-\tfrac12 z_s(\theta)\lp d+O_{s,\theta}(1),
 \label{typeexact}\\
 \C_\T(\ell)&=d G_\ell(\theta)-\tfrac12 R_\ell(z_1(\theta))\lp d
                       +O_{\ell,\theta}(1). \label{typerob}
\end{align}
\end{theorem}

\begin{proof}
Write $M=\binom dk$ and $v_d=k/d$. The ratio to the preceding
binomial coefficient with $\lfloor(d-1)\theta\rfloor$ ones is either
$d/k$ or $d/(d-k)$. Hence $1\le M/N=O_\theta(1)$ and Stirling gives
\begin{equation}\label{size}
 L=\lp N=d h(\theta)-\tfrac12\lp d+O_\theta(1).
\end{equation}
Restore forced turns, at which all rewards vanish. Take any law $P$
on the chosen words. When $r$ letters remain let $v_r$ be the fraction
of ones still required, $u_r$ the conditional probability of the next
bit being one, and $b_r$ that bit. With $v=v_r$, $u=u_r$ we have
$v'=v_{r-1}=(rv-b_r)/(r-1)$ for $r>1$.

For $f=h,g_s$ or $G_\ell$, write
$D_f(y\mid v)=f(v)+(y-v)f'(v)-f(y)$ and $r_f=f''/h''$.
At a forced endpoint $v\in\{0,1\}$ put $D_f(v\mid v)=0$.
Each $r_f$ extends smoothly to $[0,1]$ by \eqref{curvature} and
\eqref{Rdef}. The following identity separates the choice of the law
from the change in remaining composition.
\begin{equation}\label{bridge}
 d f(v_d)-\mathbb E_P\sum_{r=1}^d f(u_r)
 =\mathbb E_P\sum_{r=1}^d D_f(u_r\mid v_r)
  +\mathbb E_P\sum_{r=2}^d(r-1)D_f(v_{r-1}\mid v_r).
\end{equation}
Indeed expand the two terms at $v_r$, condition on the past and use
$u_r+(r-1)\mathbb E[v'\mid\mathrm{past}]=rv_r$. The values $r f(v_r)$
telescope. At $r=1$ all terms vanish.

\para{The entropy calculation}
For $f=h$ the first sum in expectation is
$K=\lp M-H(P)$ by the chain rule against the uniform law on all
$M$ words, whose conditional probabilities are $v_r$.
The second sum has a stronger property. Put
$c_r=(r-1)D_h(v_{r-1}\mid v_r)$. On every individual path,
\begin{equation}\label{tails}
 \sum_{r=2}^j c_r=j h(v_j)-\lp\binom{j}{jv_j}\le\lp(j+1).
\end{equation}
In fact $r h(v_r)-(r-1)h(v_{r-1})$ equals $c_r$ plus the information
of the actual bit under the uniform completion law. The remaining word
has probability $1/\binom{j}{jv_j}$. The inequality follows because
$jv_j$ is a mode of a binomial law of parameter $v_j$.
For $j=d$ the sum is $\tfrac12\lp d+O_\theta(1)$.

\para{Changing the curvature}
Write $q=r_f$, $T_1=0$ and $T_j=\sum_{r=2}^j c_r$.
The integral remainder formula and $|v_{r-1}-v_r|\le1/(r-1)$ give
\[
 (r-1)D_f(v_{r-1}\mid v_r)=q(v_{r-1})c_r+O_f(c_r/(r-1)).
\]
This holds at endpoints by continuity. The errors sum to $O_f(1)$
on every path since $T_j\le\lp(j+1)$ and
$\sum c_r/(r-1)=T_d/(d-1)+\sum_{r=2}^{d-1}T_r/[r(r-1)]$.
A second summation by parts gives
\begin{equation}\label{parts}
 \sum_{r=2}^d c_r q(v_{r-1})
 = T_d q(v_d)+\sum_{r=2}^d T_r\bigl(q(v_{r-1})-q(v_r)\bigr).
\end{equation}
Although $T_r$ is a sum over the remaining turns, \eqref{tails}
makes it known \emph{before} drawing $b_r$. The conditional mean of
the difference in parentheses is
$q'(v_r)(v_r-u_r)/(r-1)+O_f((r-1)^{-2})$.
Since $D_h(u\mid v)\ge2(u-v)^2/\ln2$ and
$\sum_{r\ge2}(\lp(r+1)/(r-1))^2<\infty$, Cauchy--Schwarz bounds
the last sum in expectation by $O_f(1+\sqrt K)$ in absolute value.
Thus the second term of \eqref{bridge} is
$\tfrac12 q(\theta)\lp d+O_{f,\theta}(1+\sqrt K)$.

\para{The maximizing law}
For $f=g_s$ the first term on the right of \eqref{bridge} lies
between $K$ and $2^{s/2}K$ by \eqref{curvature}.
The uniform law on the chosen words has $K=\lp(M/N)=O_\theta(1)$.
The maximizing law in \eqref{treevar} minimizes the left side of
\eqref{bridge}. Comparing the two laws and cancelling the common
term $\tfrac12 z_s(\theta)\lp d$ gives $K\le C_{s,\theta}(1+\sqrt K)$
for the maximizer. Thus $K=O_{s,\theta}(1)$, which proves
\eqref{typeexact} since $d|v_d-\theta|\le1$.
Use the maximizing law at $s=1$ for $f=G_\ell$. The first term in
\eqref{bridge} is now bounded in absolute value by $\|r_f\|_\infty K$.
The second is $\tfrac12 R_\ell(z_1(\theta))\lp d+O_{\ell,\theta}(1)$,
proving \eqref{typerob} by \eqref{pricechain}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
At $\theta=\theta_\ell<1/2$, substitute
$G_\ell(\theta)=B_\ell h(\theta)$ into \eqref{typerob} and use
\eqref{size}. Since $\lp d=\lp L+O_\ell(1)$, this matches
\eqref{excess} up to a bounded term. The assertions for
$\ell\ge\crit$ were proved in Section~\ref{phase} except for
sharpness at the threshold. For that take $\theta=1/2-L^{-1/4}$,
so $d\sim L$. From \eqref{typeexact}, \eqref{size} and \eqref{critical},
\[
 D_\T^{\rm grad}=d(ph-g_1)(\theta)+O(\lp d)
 \sim\frac{2(\sqrt2-p)}{\ln2}\sqrt L .
\]
Yet $P_{\crit}L-\C_\T(\crit)=d(P_{\crit}h-G_{\crit})(\theta)
+\tfrac12(R_{\crit}(z_1(\theta))-P_{\crit})\lp d+O(1)=O(1)$.
Indeed the two coefficients are $O(L^{-1})$ and $O(L^{-1/2})$,
respectively.
\end{proof}

\para{Numerical check}
For the full type at $\ell=0.1$, recursion on $(d,k)$ gives
$B_\ell L-\C_\T(\ell)-\gamma_\ell\lp L$ equal to $-0.010346$,
$-0.009987$, $-0.010026$ and $-0.010041$ at $d=512,1024,2048,4096$,
respectively, with $k=\lfloor d\theta_\ell\rfloor$.

\section{Alternations in search trees and wavelet trees}\label{app}

Label the leaves from left to right by $[N]$. For $x\in[N]^m$
write $A_\T(x)$ for the total number of changes in the local words,
read linearly. Empty words contribute zero. Closing each word gives
\begin{equation}\label{boundary}
 2k^\circ(x)-A_\T(x)=\#\{\text{vertices whose words start and end differently}\}
 \le N-1 .
\end{equation}
In the example of Section~\ref{intro:count} the words $0101,01,01$ give $A_\T=5$ and $2k^\circ=8$.

These words are the bit vectors of a wavelet tree~\cite{GVX}.
If every letter occurs, they contain $A_\T+N-1$ runs, or maximal
constant blocks. In Wilber's first bound with queries at leaves
\cite{W} (see \cite[Definition~35]{SK}), $A_\T$ counts alternations relative to the reference
tree $\T$. The strong bound uses $A^*(x)=\max_\T A_\T(x)$
\cite{CCS}. Our estimates concern the counts themselves. Encoded lengths and search costs depend on the algorithm.

\subsection{Exponential moments}
For positive weights $w_i$ and $s>0$ put
\[
 S_m(\T;w,s)=\sum_{x\in[N]^m}2^{sA_\T(x)/2}
          \prod_{j=1}^m w_{x_j}.
\]
\begin{proposition}\label{moment}
For $m\ge1$, writing $W=W_s(\T;w)$,
\begin{equation}\label{momentbound}
 S_m(\T;w,s)\le \Bigl(\sum_i w_i\Bigr) W^{m-1}\le W^m,\qquad
 \lim_{m\to\infty}\frac{\lp S_m(\T;w,s)}m=\lp W .
\end{equation}
\end{proposition}
\begin{proof}
The bounds are equalities at a leaf. Let $X_0,X_1$ be the two child values
and $b_0,b_1$ the sums of the leaf weights below them.
Since $J_s(X,Y)\ge X+Y$, $r_i=b_i/X_i\le1$.
Condition on the root word $y$. By induction the child sums are
bounded in product by
\[
 \prod_{j=1}^m X_{y_j}\prod_{i\in\{y_1,\dots,y_m\}}r_i
 \ \le\ \sqrt{r_{y_1}r_{y_m}}\prod_{j=1}^m X_{y_j}.
\]
Including root switches and summing gives, for
$v=(\sqrt{b_0},\sqrt{b_1})^{\mathsf T}$,
\[
 S_m\le v^{\mathsf T}M^{m-1}v\le(b_0+b_1)W^{m-1},\qquad
 M=\begin{pmatrix}X_0&2^{s/2}\sqrt{X_0X_1}\\
                  2^{s/2}\sqrt{X_0X_1}&X_1\end{pmatrix}.
\]
Indeed $M$ has operator norm $W$ by \eqref{join}. For the limit,
\eqref{boundary} shows that opening the cycles multiplies the weighted
cyclic sum of Section~\ref{sec:cost} by a factor between $2^{-s(N-1)/2}$ and one.
\end{proof}

Thus exact arithmetic cost is the exponential growth rate of the
weighted count $S_m(\T;\mathbf1,\ell)$ in bits per letter. In particular,
\eqref{identity} recovers the sharp gradient guarantee from switches alone,
\[
 \E_{N-1}(h(\T))^{-1}=2\lim_{m\to\infty} S_m(\T;\mathbf1,1)^{1/m}-1 .
\]
For robust cost give words
probabilities $Q_m(x)=2^{A_\T(x)/2}/S_m(\T;\mathbf1,1)$. Then
\begin{equation}\label{runrob}
 \C_\T(\ell)=\lim_{m\to\infty}
 \frac{H(Q_m)+(\ell/2)\mathbb E_{Q_m} A_\T}{m}.
\end{equation}
Indeed $m^{-1}\lp S_m$ is convex in $s$. Its derivative at $1$ is
$\mathbb E_{Q_m} A_\T/(2m)$ and converges to $\F_\T'(1)$ by secant
bounds. Expand $H(Q_m)$ and apply \eqref{tang}.

\subsection{The mean and the upper tail}
Prescribe positive letter counts $n_i$ with $\sum_i n_i=m$.
Let $\mathcal W$ be the set of words with these counts, let $X$ be uniform on
$\mathcal W$, and set
\[
 \pi_i=n_i/m,\qquad I=mH(\pi),\qquad
 \Delta_\T=I-2\mathbb E A_\T(X).
\]
A vertex $v$ receives $m_v$ letters, of which a fraction $u_v$ turn
right. These counts are fixed. The interleaving bijection of Section~\ref{sec:cost}
shows that the local words are independent and uniform subject to
their counts.

In a local word of length $n$ with $nu$ ones, two consecutive positions
differ with probability $2nu(1-u)/(n-1)$. The chain rule gives
\begin{equation}\label{meangap}
 I=\sum_v m_v h(u_v),\qquad
 \Delta_\T=\sum_v m_v d(u_v),\qquad d(u)=h(u)-4u(1-u)\ge0.
\end{equation}
In particular the mean is at most $I/2$. We ask how often the
count exceeds this scale by a fixed fraction of $I$.

\begin{theorem}[A criterion for sharp upper tails]\label{tail}
Fix $1/2<\alpha<1$ and write
$K_\T=\#\{x\in\mathcal W:A_\T(x)\ge\alpha I\}$.
For every tree and all counts,
\begin{equation}\label{fixed}
 \lp K_\T\le h(\alpha)I-c_\alpha\Delta_\T,\qquad
 c_\alpha=\lp\frac{1}{2(1-\alpha)}>0 ,
\end{equation}
with $\lp 0=-\infty$. Put $R=\Delta_\T+I/\lp m$.
If $R\le\eta_\alpha I$ for a sufficiently small $\eta_\alpha>0$, then
\begin{equation}\label{fixedlower}
 \lp K_\T\ge h(\alpha)I-O_\alpha(R).
\end{equation}
Consequently along any sequence with $m\to\infty$,
\begin{equation}\label{criterion}
 \frac{\lp K_\T}{I}\longrightarrow h(\alpha)
 \quad\Longleftrightarrow\quad
 \frac{\mathbb E A_\T(X)}{I}\longrightarrow\frac12 .
\end{equation}
\end{theorem}

\begin{proof}
\emph{Upper bound.}
At a vertex with right fraction $u$, take the weights
$X,Y$ in the proof of Lemma~\ref{tile} with $J_s(X,Y)=1$ and
$-(1-u)\lp X-u\lp Y=g_s(u)$.
Apply \eqref{momentbound} to this two-leaf tree, restricting the sum
to the prescribed local counts. Removing the common weight leaves
a sum at most $2^{m_vg_s(u)}$. Multiplication over vertices and
\eqref{gsbound} yield
\[
 \lp K_\T+\tfrac{s}{2}\alpha I
 \le\lp\sum_{x\in\mathcal W}2^{sA_\T(x)/2}
 \le\sum_v m_v g_s(u_v)
 \le p_s I-(p_s-1)\Delta_\T .
\]
Take $2^{s/2}=\alpha/(1-\alpha)$. Then
$p_s-\alpha s/2=h(\alpha)$ and $p_s-1=c_\alpha$.

\emph{Where the information lies.}
Since $I\ge (N-1)\lp m$ (entropy is minimized at counts
$m-N+1,1,\ldots,1$), we have $N-1\le R$.
Put $\epsilon=(1-\alpha)/8$. Retain vertices
with $|u_v-1/2|\le\epsilon$ and $m_v\ge n_0(\alpha)$ for a sufficiently
large constant $n_0$. On this interval $1-h(u)=O_\alpha(d(u))$.
Outside it $h(u)=O_\alpha(d(u))$. Indeed the first ratio has a finite
limit at $1/2$ by Taylor expansion, and $d/h$ is positive off the
center and tends to one at both endpoints. There are at most $N-1<m$
internal vertices with $m_v<n_0$. Thus the
discarded vertices account for $O_\alpha(R)$ bits of entropy, and
on the retained set $G$,
\begin{equation}\label{good}
 \sum_{v\in G}m_v= I+O_\alpha(R),\qquad
 \sum_{v\in G}m_v(1-h(u_v))=O_\alpha(\Delta_\T).
\end{equation}

\emph{Counting interleavings.}
Take any $\beta\in[\alpha-\epsilon,\alpha+\epsilon]$.
At a retained vertex put $n=m_v$, $u=u_v$, $j=\lceil\beta n/2\rceil$.
A local word with $j$ runs of each symbol makes $2j-1=\beta n+O(1)$
changes. Splitting the counts into positive run lengths gives
\[
 2\binom{nu-1}{j-1}\binom{n(1-u)-1}{j-1}
\]
choices. Both $\beta/(2u)$ and $\beta/(2(1-u))$ lie in a compact
subinterval of $(0,1)$, so these choices exist for $n\ge n_0$.
By Stirling's formula their binary logarithm is
\[
 n b(u,\beta/2)+O_\alpha(\lp n)
 \ \ge\ n h(\beta)-O_\alpha\bigl(n(1-h(u))+\lp n\bigr).
\]
Here $b(u,\beta/2)$ from \eqref{gs} is symmetric about $u=1/2$ with bounded
second derivative. The inequality follows since $1-h(u)\ge
2(u-1/2)^2/\ln2$.

In fact $\sum_{v\in G}\lp m_v=O_\alpha(I/\lp m)$.
Charge $(\lp m_v)/m_v$ to each visit. Along a path the retained
sizes decrease geometrically by a factor at most $1/2+\epsilon$,
so the total charge per letter occurrence is bounded.
Vertices with $m_v\ge\sqrt m$ contribute
$O_\alpha(I\lp m/\sqrt m)=O_\alpha(I/\lp m)$ by \eqref{good}. Smaller vertices charge
only letters with $n_i<\sqrt m$. There are at most $2I/\lp m$
such occurrences since each contributes more than $(\lp m)/2$ to $I$.

Use all zeros first at discarded vertices. The independent choices then
give at least $h(\beta)I-O_\alpha(R)$ bits, all with
$|A_\T-\beta I|\le C_\alpha R$ by \eqref{good}.
Taking $\beta=\alpha+C_\alpha R/I$ proves \eqref{fixedlower} for small
$\eta_\alpha$. Since $I/\lp m=o(I)$, the criterion follows.
\end{proof}

For example, take counts $(2r,r,r)$ with $r\to\infty$. Splitting
off the first letter makes both vertices fair, so the exponent is
$h(\alpha)$. Splitting off the last gives a strictly smaller upper
bound by \eqref{fixed}, although the two trees have the same shape
up to reflection.

\subsection{Choosing the tree after seeing the word}
Wilber's bound favors many changes. Run-length coding favors few,
subject to a budget on total vector length. Without a budget, peeling
off one letter at a time gives at most $2m$ changes, two per occurrence
of each letter when split off, at the price of quadratic length for
permutations.

Call a tree \emph{short} for the given counts if
\[
 D_\T=\sum_v m_v=\sum_i n_i d_i\le I+2m,
\]
where $d_i$ is the depth of leaf $i$. Such a tree exists by the
alphabetic coding argument of Gilbert and Moore~\cite{GM}. Partition
$[0,1)$ in order into intervals of lengths $\pi_i$. The dyadic interval
of depth $\lceil-\lp\pi_i\rceil+1$ containing the midpoint of interval
$i$ lies inside it. Use these prefixes and suppress unary vertices.
Write $A_*(x)=\min_{\T\ {\rm short}} A_\T(x)$, recalling that
$A^*(x)$ is the maximum over \emph{all} ordered trees.

\begin{corollary}[Extremal alternation counts]\label{perm}
As $H(\pi)\to\infty$, uniformly over the counts, for fixed $0<t<1/2$,
\begin{align}
 \lp\Pr\{A^*(X)\ge(1/2+t)I\}
   &=-\bigl(1-h(1/2+t)\bigr)I+O_t(m),\label{strong}\\
 \lp\Pr\{A_*(X)\le(1/2-t)I\}
   &=-\bigl(1-h(1/2-t)\bigr)I+O_t(m).\label{short}
\end{align}
Both estimates hold also for any single short tree. In particular,
\begin{equation}\label{uniform}
 \mathbb E\max_{\T\ {\rm short}}
 \left|\frac{A_\T(X)}{I}-\frac12\right|=O(H(\pi)^{-1/2}).
\end{equation}
\end{corollary}
\begin{proof}
Since $I/\lp m\le m$, it suffices for the upper tail to control
$\Delta_\T$. For short trees this is $O(m)$. Indeed
$1-h(u)\ge (1-2u)^2/(2\ln2)$, so
\[
 d(u)\le(2\ln2-1)(1-h(u)),\qquad
 \Delta_\T\le (2\ln2-1)(D_\T-I).
\]
For the upper tail apply Theorem~\ref{tail} to a short tree for the
lower estimate and use \eqref{fixed} for every tree for the upper
estimate. There are fewer than $4^{N-1}$ ordered tree shapes, and
$I-m\lp e\le\lp|\mathcal W|\le I$ by the multinomial formula.
Taking the union and dividing by $|\mathcal W|$ proves \eqref{strong}.

For the lower tail take $\alpha=1/2-t$ and repeat the interleaving
argument with $\epsilon=\min(\alpha,1-\alpha)/8$. Take
$\beta=\alpha-C_\alpha R/I$ to obtain at least $h(\alpha)I-O_t(m)$
bits of choices with $A_\T\le\alpha I$ on each short tree.

Conversely, store the $N-1$ initial bits separately. The remaining
$D_\T-N+1$ bits indicate whether each successive pair differs.
Their weight is exactly $A_\T$, and the local lengths are known,
so this encoding is injective. For $\lambda=\alpha/(1-\alpha)<1$,
\[
 \#\{x\in\mathcal W:A_\T(x)\le\alpha I\}
 \le 2^{N-1}\lambda^{-\alpha I}(1+\lambda)^{D_\T-N+1}
 \le 2^{h(\alpha)I+2m}.
\]
For the last step, the excess in the exponent over $h(\alpha)I$ is
a convex combination of $N-1$ and $D_\T-I$ with weights
$1-\lp(1+\lambda)$ and $\lp(1+\lambda)$. Taking the union and
dividing by $|\mathcal W|$ gives \eqref{short}.

Combining the two finite bounds, the probability that the maximum
in \eqref{uniform} exceeds $t$ is at most
$2^{1+(4+\lp e)m-2t^2 I/\ln2}$. The maximum is bounded
by $1/2$, since each local word has at most
$2m_v\min(u_v,1-u_v)\le m_v h(u_v)$ changes. Taking
$t=2/\sqrt{H(\pi)}$ for large $H(\pi)$ proves \eqref{uniform}.
\end{proof}

For counts $(3,2,2,1)$ the cutoff $\lceil3I/4\rceil$ is $12$.
Of the $1680$ words, four qualify for the best fixed tree, but eight
qualify when the tree may depend on the word, by direct enumeration.

\subsection{Equality and reflection}
For a uniform permutation of $N$ keys we have $I=N\lp N$.
With high probability the strongest reference tree and the short
wavelet tree with the fewest runs both give $(1/2+o(1))N\lp N$
changes. Adding $N-1$ initial runs leaves the leading term unchanged.
When $N$ is a power of two the complete tree has an additional
symmetry, valid at every size.

\begin{proposition}[Reflection of the count]\label{reflect}
For positive counts, a fixed ordered tree and $s>0$, the following
conditions are equivalent.
\begin{enumerate}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\item The entropy bound of Theorem~\ref{power} is tight for
$w_i=\pi_i^{p_s}$, that is, $W_s(\T;w)=1$.
\item $\mathbb E A_\T(X)=I/2$.
\item $A_\T(X)$ and $I-A_\T(X)$ have the same distribution.
\end{enumerate}
\end{proposition}
\begin{proof}
The first condition means $\pi_i=2^{-d_i}$ at every leaf. Equivalently,
every split is fair. By \eqref{meangap} this is also the second
condition. The third implies the second by taking expectations.

For the converse we construct an involution. At a fair vertex with
$r$ copies of each bit, record the first bit and two subsets $B_0,B_1$
of $[r-1]$. A cut $j\in B_i$ means that occurrences $j$ and $j+1$ of
bit $i$ lie in different runs. Keep the first bit and send
\[
                  (B_0,B_1)\longmapsto(B_1^c,B_0^c).
\]
The new run counts are $r+1-j_1,r+1-j_0$ if the old ones were
$j_0,j_1$. Their difference is unchanged, so the runs still interleave
from the prescribed first bit. The number of changes $a=j_0+j_1-1$
becomes $2r-a$. Apply this map at every vertex and interleave.
Since $\sum_v m_v=I$ for fair splits, the resulting word has exactly
$I-A_\T$ changes.
\end{proof}

\phantomsection\addcontentsline{toc}{section}{References}
\markboth{Alternations in search trees and wavelet trees}{}
\makeatletter\let\@mkboth\@gobbletwo\makeatother

\begingroup
\small
\begin{thebibliography}{LCJW}
\setlength{\itemsep}{1.75pt plus 1pt minus 1pt}
\raggedright
\bibitem[AP]{AP} J.~M. Altschuler and P.~A. Parrilo,
\emph{Acceleration by stepsize hedging II: Silver stepsize schedule for
smooth convex optimization}, \arx{2309.16530}.
\bibitem[B]{Bell} L. Bell,
\href{https://www.primalspace.me/papers/gradient-descent-dimension-gaps/horizon-dimension-bounds.pdf}{\emph{Predetermined gradient descent: horizon, dimension, and step signs}}, preprint, 2026.
\bibitem[CCS]{CCS} P.~Chalermsook, J.~Chuzhoy and T.~Saranurak,
\href{https://www.theoryofcomputing.org/articles/v019a008/}{\emph{Pinning down the strong Wilber-1 bound for binary search trees}},
Theory Comput. \textbf{19} (2023), article 8, 1--71.
\bibitem[GK]{GK} L.~Guo and W.~Keigher,
\href{https://arxiv.org/abs/math/0407155}{\emph{Baxter algebras and shuffle products}},
Adv. Math. \textbf{150} (2000), 117--149.
\bibitem[GM]{GM} E.~N. Gilbert and E.~F. Moore,
\href{https://doi.org/10.1002/j.1538-7305.1959.tb01583.x}{\emph{Variable-length binary encodings}},
Bell Syst. Tech. J. \textbf{38} (1959), 933--967.
\bibitem[GSW]{GSW} B. Grimmer, K. Shu and A.~L. Wang,
\emph{Composing optimized stepsize schedules for gradient descent}, \arx{2410.16249}.
\bibitem[GVX]{GVX} R.~Grossi, J.~S. Vitter and B.~Xu,
\href{https://doi.org/10.1109/CCP.2011.16}{\emph{Wavelet trees: From theory to practice}},
Proc. First Int. Conf. Data Compression, Communications and Processing (2011), 210--221.
\bibitem[L1]{L1} X.~Li,
\emph{Entropy rigidity at the Silver rate of gradient descent:
a perspective from arithmetic tensor geometry},
\href{https://hexagonmath.org/2612.03862v1}{hexagon:2612.03862v1}, 2026.
\bibitem[L2]{L2} X.~Li,
\emph{The geometry of step sizes at the Silver rate:
R\'enyi entropy, Hausdorff limits, and arithmetic tensor costs},
\href{https://hexagonmath.org/2612.04030v1}{hexagon:2612.04030v1}, 2026.
\bibitem[LCJW]{LCJW} Y.~Liu, K.~Chen, R.~Jiang and T.~Wang,
\emph{Optimal recursive composition and dyadic phase laws for gradient descent with predetermined stepsizes}, \arx{2609.11788}.
\bibitem[OAI]{ATG} OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Arithmetic-tensor-geometry-December-11-2026/README.md}{\emph{Arithmetic tensor geometry}}, preprint, December 11, 2026.
\bibitem[SK]{SK} Y.~Sadeh and H.~Kaplan,
\href{https://doi.org/10.4230/LIPIcs.STACS.2023.53}{\emph{Dynamic binary search trees: Improved lower bounds for the Greedy-Future algorithm}},
STACS 2023, LIPIcs \textbf{254}, article 53.
\bibitem[SB]{SB} P.~Schulte and G.~B\"ocherer,
\emph{Constant composition distribution matching}, \arx{1503.05133}.
\bibitem[SG]{SG} P.~Schulte and B.~C. Geiger,
\emph{Divergence scaling of fixed-length, binary-output, one-to-one distribution matching},
\arx{1701.07371}.
\bibitem[W]{W} R.~Wilber,
\href{https://doi.org/10.1137/0218004}{\emph{Lower bounds for accessing binary search trees with rotations}},
SIAM J. Comput. \textbf{18} (1989), 56--67.
\bibitem[ZJ]{ZJ} Z.~Zhang and R.~Jiang,
\href{https://doi.org/10.1137/25M173898X}{\emph{Accelerated gradient descent by concatenation of stepsize schedules}},
SIAM J. Optim. \textbf{36} (2026), 1182--1210.
\end{thebibliography}
\endgroup
\end{document}